\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=26mm,right=26mm,top=24mm,bottom=26mm,headheight=15pt,headsep=6mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem,xcolor,fancyhdr}
\usepackage[hypertexnames=false,bookmarksnumbered=true]{hyperref}
\definecolor{accent}{HTML}{135D64}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdfauthor={Yangcheng Li},
 pdftitle={Intrinsic Structure and Degree-Spectrum Classification of Compatibility Obstructions},
 pdfsubject={Faithful coset actions of projection closures of finite group relations},
 pdfkeywords={subdirect product, projection closure, chief factor, transitive group, commutator}}
\newcommand{\runningtitle}{Intrinsic Structure and Degree Spectrum}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\newtheorem*{mainC}{Theorem C}
\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em,topsep=4pt,itemsep=3pt,parsep=0pt}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathcal E}
\newcommand{\core}{\operatorname{core}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.12em #1}}
\newcommand{\J}{\mathcal J}
\newcommand{\M}{\mathcal M}
\newcommand{\C}{\mathcal C}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\UT}{\operatorname{UT}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Spec}{\operatorname{Spec}}
\begin{document}
\title{Intrinsic Structure and Degree-Spectrum\\ Classification of Compatibility Obstructions}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Let \(H\) be a subgroup of a product of \(m\) finite groups. Let
\(P\) consist of all tuples whose projection on each \(k\)-set of
coordinates belongs to the corresponding projection of \(H\), where
\(2\le k<m\). We determine when the faithful image of \(P\) acting on
\(P/H\) is a prescribed nontrivial transitive action \(Q\) on \(Q/L\),
allowing \(m\) and the factors to vary. To each maximal chain of
join-irreducible normal subgroups of \(Q\) we associate the common
centralizer of its chief factors. Let \(\rho\) be the least number of
these centralizers with intransitive intersection, or infinity if
there is no such intersection. The possible test arities are exactly
\(2\le k<\rho\). They are unbounded precisely when the Fitting
subgroup is transitive. Actions with matching chief-factor characters
can have spectra of arbitrarily different sizes. For \(3\le\rho<\infty\)
the permutation degree is at least \(2\cdot3^\rho\), with equality
exactly for the parity action of \(S_3^\rho\). We also classify the
actions for \(m\le2k\) and determine how many tests force an abelian
regular normal subgroup.
\end{abstract}


\section{Projection tests and the action on cosets}\label{sec:intro}

An even-parity constraint on \(m\) coordinates disappears on every proper
projection. For the subgroup of even words in \(C_2^m\), the two cosets
describe exactly what the projections fail to distinguish. For a subgroup
that is not normal, multiplying cosets need not make sense. Translation
on the cosets still does. We ask how that permutation action restricts
the number of coordinates one can inspect at a time.

Let \(I\) have size \(m\) and let \(H\le G=\prod_{i\in I}G_i\), with
all groups finite. For \(E\subseteq I\), write \(\pi_E\) for projection.
For \(2\le k<m\) define
\[
 H^{[k]}=\{x\in G:\pi_E x\in\pi_E H\ \text{for every }E\in\tbinom Ik\}.
\]
Passing these tests includes passing all smaller ones. Set \(P=H^{[k]}\).
When \(H<P\), its \emph{obstruction action} is the faithful image of
left translation on \(P/H\). Equivalently the acting group and point
stabilizer are
\[
 Q=P/\core_P(H),\qquad L=H/\core_P(H),\qquad
 \core_P(H)=\bigcap_{p\in P}pHp^{-1}.
\]
We consider actions up to permutation isomorphism. Write \(Q/L\)
for the set of left cosets and call \(L\) \emph{core-free} if
\(\core_Q(L)=1\). For a fixed finite group \(Q\ne1\) and a core-free subgroup \(L\), let
\(\Spec(Q,L)\) consist of all integers \(k\ge2\) realized this way,
allowing \(m>k\) and the factors to vary. The degree in this spectrum
is the \emph{test arity} \(k\). We distinguish it from the
\emph{permutation degree} \(n=[Q:L]\) and from the total number \(m\)
of coordinates. We keep the entire action fixed when varying \(k\).

\subsection{Reading the spectrum from the group}

Write \(\J=\J(Q)\) for the poset of nonidentity normal subgroups \(J\)
having a unique largest proper \(Q\)-normal subgroup \(J^-\) inside \(J\).
These are the join-irreducibles of the normal subgroup lattice. The
section \(J/J^-\) is a chief factor, that is, a section \(A/B\) of
\(Q\)-normal subgroups with \(B<A\) and no intervening \(Q\)-normal
subgroup. Its centralizer is the kernel of the conjugation action on
the section. Let \(\C\) be the family of maximal chains in \(\J\).
For a chain \(c\), let \(|c|\) count its members. Set
\begin{align}
 C_J&=C_Q(J/J^-)=\{x\in Q:[J,x]\le J^-\},&
 Z_c&=\bigcap_{J\in c} C_J\quad(c\in\C),\label{eq:Z}\\
 \rho(Q,L)&=\min\Big\{t\ge1:\ \exists c_1,\ldots,c_t\in\C,\
      L\Big(\bigcap_{i=1}^t Z_{c_i}\Big)\ne Q\Big\}.
 \label{eq:rho}
\end{align}
The minimum of an empty feasible set is infinity. A normal subgroup
\(D\) is transitive exactly when \(LD=Q\). Thus \(\rho\) measures how
many chains are needed to lose transitivity.

\begin{mainA}[Intrinsic spectrum]
For every finite faithful transitive action of degree greater than one,
\[
 \Spec(Q,L)=\{k\in\mathbb Z:2\le k<\rho(Q,L)\},\qquad
 \rho(Q,L)=\infty\ \Longleftrightarrow\ F(Q)L=Q,
\]
where \(F(Q)\) is the Fitting subgroup. For each admissible \(k\)
one can construct a realization with
\[
                m\le \sum_{c\in\C}(k|c|+1).
\]
\end{mainA}

The same centralizers decide realizability and supply a construction.
Both steps can bypass the enumeration of normal subgroups minimal
among those supplementing \(L\). The number of maximal chains can be large.
Section~\ref{sec:spectrum} explains how to combine blocks of coordinates
when different chains impose the same restrictions.

\begin{mainB}[Minimum permutation degree]
If \(3\le r=\rho(Q,L)<\infty\), then
\[
                         [Q:L]\ge 2\cdot3^r .
\]
Equality holds precisely for \(Q=S_3^r=C_3^r\rtimes C_2^r\) acting on
the cosets of the even-sum hyperplane in \(C_2^r\), with each sign
inverting its own copy of \(C_3\). At fixed arity \(k\ge2\), the least
degree among realizable actions with intransitive Fitting subgroup
is \(2\cdot3^{k+1}\). The minimum number of coordinates for the unique
minimizing action is \((k+1)^2\).
\end{mainB}

At \(k=2\) the smallest such action has degree \(54\).
It can be realized on nine coordinates, and fewer do not suffice. The two bounds have different proofs. The
coordinate count comes from a covering problem in
Section~\ref{sec:parity}. The degree bound in Section~\ref{sec:degree}
comes from identifying the chief factors that contribute to the index.

\begin{mainC}[Uniform tests at and above half coverage]
Fix \(2\le k<m\). When \(m<2k\), the possible actions are precisely the groups
\(A\rtimes L\) on \(A\) with \(A\) abelian and \(L\le\Aut(A)\).
When \(m=2k\), they are precisely
\[
       A\rtimes L\text{ on }A,\qquad
       \Inn(A)\le L\le\Aut(A),\qquad [[A,A],A]=1.
\]
In both cases \(A\) is finite and nontrivial, and \((a,\ell)\) sends
\(x\) to \(a\ell(x)\). When \(m>2k\), an action with no regular subgroup
can occur.
\end{mainC}

\subsection{Background and strategy}

For a general relation, equality with the join of its projections is
the familiar question of \(k\)-representability
\cite[Proposition~4.2]{Gottlob}. For groups this is \(H^{[k]}=H\).
When equality fails, the action retains both the index and the
point stabilizer.

The normal case fits the theory of quotients of subdirect products.
Gorchakov's lemma and the argument of Kearnes, Mayr and Ru\v{s}kuc
bound the nilpotency class of \(P/H\) by one less than the number
of factors when \(H\trianglelefteq P\) and both are subdirect \cite{Gor65,KMR}. Grouping coordinates by a cover
gives the corresponding necessary bound for projection tests. Indeed,
the projections onto the members of a cover embed \(P\) in the
product of their images, and \(H\) has the same images.
Kuckuck's half-coverage result concerns virtual surjectivity and
virtually abelian quotients \cite[Corollary~3.4]{Ku}. In our problem
the image of \(H\) in the faithful group can be a nontrivial point
stabilizer. Theorem~C classifies the entire action in two ranges.

Our fixed-family criterion uses familiar ingredients. Upper faces of
cubes occur in the Host--Kra construction \cite[Appendix~B]{GTZ}
and in the group construction of \cite[Lemma~3.1]{KMR}.
Higher commutators give structural information about subdirect
products \cite[Theorem~4.1]{MR} and have relational descriptions
\cite{Opr}. We use the symmetric commutator identity of Li and Wu
\cite[Theorem~1.1]{LW}. The intersection over arbitrary repetitions
of labels is the extended commutator of Aichinger and Mudrinski
\cite[Section~9]{AMseq}. Join-irreducibles and their centralizers
are standard in commutator theory, including its applications to
finite groups \cite{IKKW}.

The test-labelling criterion and its reformulation by persistent
sets are preliminary results. We give their group proofs to keep
the hypotheses explicit. The main step in Theorem~A is to replace
quantification over all lists of labels by intersections of subgroups
of \(Q\). The same calculation constructs the labels directly.
Section~\ref{sec:parity} illustrates both the spectrum and the separate
coordinate problem. Section~\ref{sec:gap} explains why knowing the
individual chief factors does not suffice. Section~\ref{sec:graph}
proves Theorem~C with the tests fixed. Sections~\ref{sec:joint}
and~\ref{sec:degree} prove Theorem~B by identifying which chief factors
contribute to the index.

\section{Realization for a prescribed family}\label{sec:design}

A test family \(\E\) consists of nonempty proper subsets covering \(I\). It is \emph{pair-covering} when every coordinate pair occurs in a test.
Write \(H^{[\E]}=\bigcap_{E\in\E}\pi_E^{-1}\pi_E H\).
A \emph{relative realization} of a given action uses \(H<P\le G\) with
\(\pi_E H=\pi_E P\) on the tests. It is \emph{absolute} if
\(P=H^{[\E]}\). We may restrict each coordinate group to the common
one-coordinate image. The action is always the faithful image on \(P/H\).

For a list \(N_1,\ldots,N_s\) of normal subgroups of \(Q\), let
\[
 \Sigma(N_1,\ldots,N_s)=\prod_{\sigma\in S_s}
     [N_{\sigma(1)},\ldots,N_{\sigma(s)}],
\]
where brackets are left-normed, \([x,y]=x^{-1}y^{-1}xy\), and a unary
bracket is its argument. Occurrences are distinguished even when the
groups agree. For subgroups, brackets denote subgroups generated by
the corresponding element commutators. Products of normal subgroups
can be taken in any order. For normal \(A,B,C\) we use
\[
 [A,B]\le A\cap B,\qquad [AB,C]=[A,C][B,C].
\]
The product rule follows from \([ab,c]=[a,c]^b[b,c]\), with
\(x^b=b^{-1}xb\). Deleting an entry from a bracket of length at least
two enlarges it weakly, by the first inclusion and monotonicity of
each subsequent step. The same holds for \(\Sigma\). For nonempty sets \(U,W\) of labelled occurrences,
\begin{equation}\label{eq:fat}
                 [\Sigma(U),\Sigma(W)]\le\Sigma(U\cup W).
\end{equation}
Indeed, for disjoint lists this follows from the fat commutator identity
\cite[Theorem~1.1]{LW}, using distributivity of commutation over
normal products. For overlap, first use disjoint copies and then delete
the duplicated occurrences.

\begin{theorem}[Test labels]\label{thm:test}
Let \(\M=\M(Q,L)\) be the set of inclusion-minimal members of
\(\{N\trianglelefteq Q:NL=Q\}\).
The action \(Q/L\) has a relative realization if and only if one can
choose \(N_E\in\M\) for every \(E\in\E\) so that
\begin{equation}\label{eq:cover}
 \Sigma(N_E:E\in U)=1\qquad
      \text{whenever }U\subseteq\E,\quad\bigcup_{E\in U}E=I.
\end{equation}
It suffices to check inclusion-minimal covers. If every coordinate pair
lies in a test, the criterion also characterizes absolute realization.
\end{theorem}

\begin{proof}
Write \(q:P\to Q\) for the action map with \(H=q^{-1}L\) and
\(D_S=q(\ker(\pi_S|_P))\). These normal subgroups decrease with \(S\).
They satisfy
\begin{equation}\label{eq:diagram}
 D_\varnothing=Q,\qquad D_I=1,\qquad
 [D_S,D_T]\le D_{S\cup T},\qquad LD_E=Q\quad(E\in\E).
\end{equation}
The commutator inclusion holds before applying \(q\), coordinate by
coordinate. The last assertion follows from the projection equalities.
Choose \(N_E\le D_E\) in \(\M\). Every factor of a cover commutator
lies in \(D_I\). Deletion gives the assertion on minimal covers.

Conversely, put \(D_\varnothing=Q\) and, for \(S\ne\varnothing\), set
\[
 D_S=\prod_{\substack{U\subseteq\E\\ S\subseteq\bigcup_{E\in U}E}}
                      \Sigma(N_E:E\in U).
\]
This is decreasing. Equation~\eqref{eq:fat} gives the commutator inclusion
for nonempty indices, and normality handles the empty index. The cover
condition gives \(D_I=1\), and \(D_E\ge N_E\).

For clarity, we construct an ambient group realizing these data. In
\(Q^{2^I}\) let \(a_S(g)\) have value \(g\in D_S\) at \(U\supseteq S\)
and value \(1\) elsewhere. Then
\[
 [a_S(g),a_T(h)]=a_{S\cup T}([g,h]).
\]
Fix a linear order extending inclusion. Every element of the group
generated by these functions has a unique expression
\[
                   f(U)=\prod_{S\subseteq U}^{\longrightarrow}g_S,
                     \qquad g_S\in D_S.
\]
Indeed, if \(S\) precedes \(T\), then \(S\cup T\) is \(T\) or comes
later. The commutator identity shows that each earlier subgroup
normalizes the subgroup generated by its successors. This gives
existence by induction. In \(f(S)\) the last coefficient is \(g_S\),
and all previous ones have proper subset indices, giving uniqueness.

For coordinate \(i\) restrict a function to the sets omitting \(i\).
Use the image as \(G_i\). These restrictions jointly recover all
coefficients except \(g_I\), which is forced to be \(1\). Identify the
function group with its image \(P\) in the product. It is determined
by its pair projections. In fact any tuple passing all pairs gives
identical coefficients on overlapping restrictions, by uniqueness
and a witness for the pair. The resulting coefficients on proper
subsets assemble a single function.

Evaluation \(q(f)=f(I)\) is onto by constant functions. By uniqueness on the restrictions,
\[
 f\in\ker(\pi_S|_P)\quad\Longleftrightarrow\quad
      g_T=1\quad\text{whenever }S\nsubseteq T.
\]
The remaining coefficients belong to \(D_S\) by monotonicity. It follows that
\(q(\ker(\pi_S|_P))=D_S\), with the reverse inclusion supplied by
\(a_S(g)\). Set \(H=q^{-1}L\). Then \(LD_E=Q\) gives
\(P=H\ker(\pi_E|_P)\), and core-freeness identifies the faithful image.
Under pair coverage we have
\(P\le H^{[\E]}\le P^{[2]}=P\), as required.
\end{proof}

The minimality in \(\M\) concerns transitivity. Its members need not
be minimal nonidentity normal subgroups. One may use any transitive
normal labels in the sufficiency direction by shrinking them.
For example, if \(\M=\{N\}\) and \(\tau\) is the minimum size of a
cover, the relative criterion reduces to \(\gamma_\tau(N)=1\), where
\(\gamma_1(N)=N\) and \(\gamma_{i+1}(N)=[\gamma_i(N),N]\).

\section{Descending chains and the spectrum}\label{sec:spectrum}

\subsection{A finite evaluation of repeated commutators}

Say a normal subgroup \(N\) is \emph{active at} \(J\in\J\) if
\([J,N]=J\). Since every proper \(Q\)-normal subgroup inside \(J\)
lies in \(J^-\), activity means \(N\not\le C_J\). For \(c\in\C\), set
\[
                      F_c=\{N\in\M:N\not\le Z_c\}.
\]
Thus a label belongs to \(F_c\) if it acts nontrivially at some member
of \(c\). Put \(d=\max_{c\in\C}|c|\).

\begin{lemma}[Expansion along chains]\label{lem:chain}
For \(s\ge1\) the bracket \([N_1,\ldots,N_s]\) is the product of the
last members \(J_s\) of all sequences in \(\J\) satisfying
\begin{equation}\label{eq:path}
 J_1\le N_1,\qquad J_i\le[J_{i-1},N_i]\quad(2\le i\le s).
\end{equation}
Consequently, for any list of normal subgroups with nontrivial
\(\Sigma\) there is a maximal chain \(c\) such that at most \(|c|\)
occurrences satisfy \(N_i\le Z_c\). For a list in \(\M\), this
means at most \(|c|\) occurrences outside \(F_c\).
\end{lemma}

\begin{proof}
Each normal subgroup is the product of the join-irreducibles below
it. This follows by splitting each nontrivial reducible member as a
product of two proper normal subgroups and iterating. Apply this first
to \(N_1\), distribute the next commutator over the resulting product,
and decompose each resulting factor separately. Iteration gives
\eqref{eq:path}, with the empty product interpreted as \(1\). This
argument requires no join-primality.

For a nontrivial symmetric commutator choose one permutation with a
nontrivial bracket and a sequence contributing to it. The sequence
decreases weakly. Extend its distinct members to a maximal chain \(c\).
Whenever \(i>1\) and \(J_i=J_{i-1}\), the label \(N_i\) is active there.
The first occurrence and at most \(|c|-1\) strict drops account for all
exceptions.
\end{proof}

For \(U,N\trianglelefteq Q\) write \(R_N(U)\) for the eventual value of
\(U,[U,N],[[U,N],N],\ldots\). This is the largest normal subgroup
\(W\le U\) with \([W,N]=W\), by monotonicity. Each \(R_N\) preserves
products of normal subgroups, since a common sufficiently large iterate
does so. More explicitly,
\begin{equation}\label{eq:R}
                    R_N(U)=\prod_{\substack{J\in\J,\ J\le U\\{[J,N]}=J}} J.
\end{equation}
Every displayed factor survives. For the reverse inclusion distribute
\(R_N\) over the irreducibles below \(U\). If \(J\) is inactive then
\(R_N(J)\le J^-\), so \(R_N(J)=R_N(J^-)\) by idempotence and
monotonicity. Induction proves the equality.

For a nonempty finite set \(S\) of normal subgroups, define
\[
 R(S)=\bigcap_{\substack{s\ge1\\N_1,\ldots,N_s\in S}}\Sigma(N_1,\ldots,N_s).
\]
By Mayr's formula \cite[Lemma~3.6]{Mayr}, \(\Sigma\) represents the
higher congruence commutator for groups. Thus \(R(S)\) is the
extended commutator with empty fixed list in \cite[(9.1)]{AMseq}. Call \(S\) \emph{persistent} if every such
list has nontrivial symmetric commutator. The empty set is persistent
by convention, and \(R(\varnothing)=Q\).

\begin{theorem}[Stable value]\label{thm:stable}
For a nonempty \(S=\{N_1,\ldots,N_t\}\), every list on \(S\) in which
each member occurs at least \(d+1\) times has symmetric commutator
\begin{equation}\label{eq:stable}
                 R(S)=
 \prod_{\sigma\in S_t} R_{N_{\sigma(t)}}\cdots R_{N_{\sigma(1)}}(Q).
\end{equation}
In particular a nonempty \(S\subseteq\M\) is persistent if and only if
\(S\subseteq F_c\) for some maximal chain \(c\).
\end{theorem}

\begin{proof}
Fix a permutation. Each composition on the right is an ordinary
left-normed bracket starting at \(Q\), followed in that order by long
constant blocks of the labels. We can make each block as long as
desired. Deleting \(Q\) and surplus entries shows that this subgroup
is contained in the symmetric commutator of any prescribed list on
\(S\). Thus the product is contained in \(R(S)\).

Conversely take any ordering of the long list and expand it by
Lemma~\ref{lem:chain}. In every contributing sequence, each label has
at least one occurrence at which \(J_i=J_{i-1}\) with \(i>1\).
Select one such occurrence per label. In chronological order these
specify a permutation. Starting at \(Q\), apply the stable operators in
this order. At each selected occurrence the current input contains
the corresponding \(J_i\), by descent from the previous selected
member. The output still contains it by activity. Thus the final output
contains \(J_s\). Taking products proves the reverse inclusion.

For the last assertion, a list with exactly \(d+1\) copies of
every label attains the intersection. Thus persistence is equivalent
to \(R(S)\ne1\). To expand a composition in \eqref{eq:stable}, apply
\eqref{eq:R} to each normal factor separately at each step. Since
every \(R_N\) preserves products, the result is the product of the
endpoints of the weakly descending sequences of irreducibles with
one active member for each successive label. A nontrivial product
gives such a sequence and hence a maximal chain containing it. Conversely, given active members
on one chain, order the labels by decreasing chosen member, allowing
ties. The corresponding composition contains the last chosen member.
This proves the criterion.
\end{proof}

\subsection{What changes if every label must recur?}

There is a distinction between taking a product over all orders and
following one infinite sequence. For a sequence in a nonempty \(S\)
in which every label occurs infinitely often, start at \(U\trianglelefteq Q\)
and replace the current subgroup \(W\) by \([W,N]\) at each step.

\begin{proposition}\label{prop:recur}
Every such sequence stabilizes at
\[
        \prod_{\substack{J\in\J,\ J\le U\\{[J,N]}=J\ \text{for all }N\in S}}J.
\]
The value is nontrivial exactly when some chief factor below \(U\)
admits a nontrivial action of every label.
\end{proposition}

\begin{proof}
Descent and recurrence give a common fixed subgroup. Every displayed
factor survives all steps. Conversely, a common fixed subgroup is
unchanged by any sequence of the \(R_N\). Apply \(d\) repetitions of
a word containing every label to that fixed subgroup. Distributing
each operator over the previous product as above gives weakly
descending sequences with at most \(d-1\) drops. At least one complete
word has no internal drop, hence its constant member is active for every
label. The final member lies below it.

For any chief factor \(A/B\) with \(A\le U\), choose a \(Q\)-normal
\(J\le A\) minimal subject to \(J\not\le B\). Then \(JB=A\), and
\(J\cap B\) contains every proper \(Q\)-normal subgroup of \(J\).
Thus \(J\in\J\), \(J^-=J\cap B\), and \(J/J^-\simeq A/B\)
equivariantly for conjugation by \(Q\). This also proves the converse
to using the factors \(J/J^-\).
\end{proof}

\subsection{From chain centralizers to coordinates}

\begin{proof}[Proof of Theorem~A]
For \(D\trianglelefteq Q\), the condition \(LD=Q\) is equivalent to \(D\)
containing some \(N\in\M\), by finiteness. Thus \(F_{c_1},\ldots,F_{c_t}\)
cover \(\M\) precisely when \(L(\bigcap_i Z_{c_i})\ne Q\).
By Theorem~\ref{thm:stable}, \(\rho\) is the least number of persistent
sets covering \(\M\).

\emph{Necessity.}
Take a realization at arity \(k\) with the labels of
Theorem~\ref{thm:test}. For a persistent family of labels, the
tests with labels in that family must miss a coordinate by
\eqref{eq:cover}. If \(t\le k\) persistent families cover \(\M\),
choose one missed coordinate per family. A single \(k\)-set contains
all the chosen coordinates. Its label belongs to one of those
families, a contradiction.

\emph{Construction.}
Let \(2\le k<\rho\). For each \(c\in\C\) take a block \(B_c\) of
\(k|c|+1\) coordinates, with the blocks disjoint. On their union
\(I\) label every \(k\)-set \(E\) by
\begin{equation}\label{eq:direct}
                N_E=\bigcap_{c:\,E\cap B_c\ne\varnothing} Z_c .
\end{equation}
This is a transitive normal subgroup, since at most \(k\) chains
occur in the intersection. If a cover had nontrivial symmetric
commutator, Lemma~\ref{lem:chain} would give a chain \(c\) for which
at most \(|c|\) of its labels are contained in \(Z_c\). But every
test meeting \(B_c\) has such a label by \eqref{eq:direct}. Together
they cover at most \(k|c|\) points of that block, a contradiction.
By Theorem~\ref{thm:test} the realization is absolute, since every pair
lies in some test. Minimality of the labels is unnecessary in this direction.

\emph{The infinite case.}
In fact
\begin{equation}\label{eq:fit}
                         F(Q)=\bigcap_{c\in\C}Z_c .
\end{equation}
If a normal subgroup \(N\) is active at \(J\), then \(J=[J,N]\le N\)
and every term of the lower central series of \(N\) contains \(J\).
Hence \(F(Q)\) lies in the intersection. Conversely apply
Lemma~\ref{lem:chain} to \(d+1\) copies of the intersection. They
are inactive everywhere, so their bracket is trivial. The intersection
is normal and nilpotent, proving \eqref{eq:fit}. Since \(\C\) is
finite, \(\rho=\infty\) exactly when this intersection is transitive.
\end{proof}

\paragraph{Combining blocks.}
If several chains give the same \(Z_c\), one block suffices for the
whole class. Give it size \(kh+1\), where \(h\) is the greatest
chain length in the class. The proof applies to whichever chain
Lemma~\ref{lem:chain} produces. A second option, if \(\M\) is known,
is to take the distinct maximal sets \(F\) among the \(F_c\), retaining
one empty set if all are empty. Give each a block of size \(kd+1\).
For a test choose a label in \(\M\) outside the union of the at most
\(k\) sets whose blocks it meets. This is possible since \(k<\rho\).
If a cover had nontrivial symmetric commutator, choose the chain
\(c\) given by the lemma and some \(F\supseteq F_c\).
At most \(d\) occurrences have labels outside \(F\), and only their
tests can meet its block. Again they cannot cover it.

\paragraph{Sharpness of the repetition bound.}
For \(d\ge2\) let \(Q\) be the dihedral group of order \(2^{d+1}\)
with rotation \(x\) of order \(2^d\). Its \(d\) nontrivial rotation
subgroups form a chain of join-irreducibles since each is cyclic
of prime-power order. The group \(Q\) itself is the product of two
distinct maximal subgroups of index two. Thus \(Q\notin\J\)
and all members of \(\J\) have orders among \(2,4,\ldots,2^d\).
The maximum chain length is exactly \(d\). Inversion by a reflection gives
\(\gamma_i(Q)=\langle x^{2^{i-1}}\rangle\) for \(i\ge2\).
For \(L=1\) the sole transitive label is \(Q\), so \(d\) copies still give a
nontrivial bracket while \(d+1\) give \(1\). The least uniform cover
size is \(\ceil{m/k}\), hence the minimum coordinate count here is
\(kd+1\). For \(d=1\) take \(Q=C_2\). These examples establish
sharpness of the multiplicity threshold and the single-block cost.
The general coordinate estimate in Theorem~A is an upper bound.

\section{The parity actions and their exact coordinate cost}\label{sec:parity}

Let \(r\ge2\), \(V=\F_3^r\), \(T=\F_2^r\), and set
\[
 Q_r=V\rtimes T\simeq S_3^r,\qquad
 L_r=\{t\in T:\textstyle\sum_{j=1}^r t_j=0\}.
\]
The sign \(t_j\) acts on \(V_j\), the \(j\)th coordinate line, by
\((-1)^{t_j}\). A normal subgroup inside \(L_r\) centralizes \(V\)
and is therefore trivial. The degree is \(2\cdot3^r\).

For this section, a \emph{blocker} is a subset of \(I\) that no test
contains it. Write \(C(v,b,t)\) for the least number of \(b\)-subsets
of a \(v\)-set needed to contain every \(t\)-subset, and put
\(C(v,b,t)=\infty\) for \(b<t\). For covering designs with few blocks see \cite{Mills}.

\begin{theorem}\label{thm:parity}
One has \(\rho(Q_r,L_r)=r\). For a pair-covering family \(\E\), the
parity action occurs precisely when there are \(r\) blockers, allowing
repetition, such that every test is disjoint from at least one blocker.
For all \(k\)-sets on \(m>k\ge2\) coordinates this is equivalent to
\begin{equation}\label{eq:covering}
                         C(m,m-k-1,k)\le r .
\end{equation}
In particular, when \(r=k+1\), the least \(m\) is \((k+1)^2\).
\end{theorem}

\begin{proof}
For any normal supplement \(N\) of \(L_r\), the quotient \(Q_r/N\)
is an image of the \(2\)-group \(L_r\). Thus \(V\le N\).
The minimal supplements are \(N_u=V\rtimes\langle u\rangle\), one
for each odd-weight \(u\in T\). Write \(\supp(u)=\{j:u_j=1\}\)
and \(V_D=\bigoplus_{j\in D}V_j\).
Commuting signs with translations gives
\[
 [N_u,N_v]=V_{\supp(u)\cup\supp(v)},\qquad
 [V_D,N_w]=V_{D\cap\supp(w)}.
\]
Indeed either of two initial signs suffices to produce a whole
translation line. Each later sign must be active there to retain it.
For a list of length at least two, \(\Sigma\ne1\) therefore means
that at some \(j\) at most one occurrence has zero \(j\)th sign.
The exceptional occurrence can be placed first. Two zeros either kill
the line at the first bracket or prevent it from surviving a later one.

A family is persistent exactly when its vectors share a support
coordinate, as is seen by taking every label twice. The \(r\)
coordinate families cover all labels. The \(r\) unit vectors require
different families, proving the value of \(\rho\).

Given a valid labelling \(u(E)\), set
\[
               M_j=I\setminus\bigcup_{E:\,u_j(E)=1}E .
\]
If \(M_j\) lies in one test, adjoining that test to the active tests
gives a cover with at most one zero at \(j\), contradicting
\eqref{eq:cover}. Every test misses some \(M_j\) because its label
has odd weight. Conversely, label each test by a unit vector of a
blocker it misses. At each \(j\), a cover must contain at least two
inactive tests to cover \(M_j\). Thus \eqref{eq:cover} holds.

For the uniform design, shrink each blocker to size \(k+1\). The
complements give precisely the covering problem \eqref{eq:covering}.
If there are \(k+1\) blockers and two meet, a common point and one
point from each remaining blocker extend to a \(k\)-set meeting them
all. Hence the blockers are disjoint. Conversely \(k+1\) disjoint
blocks of size \(k+1\) suffice.
\end{proof}

One can also read this value of \(\rho\) directly from \eqref{eq:rho}.
If \(J\in\J(Q_r)\) lies outside \(V\), then
\([J,Q_r]\le J\cap V\le J^-\) because \(Q_r/V\) is abelian.
Within \(V\), the only join-irreducibles are the lines \(V_j\).
Indeed subtracting a vector from its image under a single sign
isolates that component. A maximal chain therefore contributes at
most one sign condition, and each condition occurs. For \(r=3\)
the calculation is
\[
\begin{array}{c|c|c}
\text{signs required to vanish}&
 \text{image in }T\text{ of the intersection}&
 \text{transitive on }Q_3/L_3\\ \hline
 1 & \langle e_2,e_3\rangle &\text{yes}\\
 1,2 &\langle e_3\rangle &\text{yes}\\
 1,2,3&0&\text{no}
\end{array}
\]
Here \(e_j\) are the unit sign vectors and the first column lists
indices. The first two intersections contain an odd sign.

For \(k=2\), partition nine coordinate indices into three triples. Each pair
misses at least one triple. Assign the corresponding unit sign.
Every cover must use at least two pairs meeting each triple, so the
labelling works. This realizes an action on \(54\) cosets.
The nine indices belong to the direct product and the \(54\) points
belong to the coset action.

\section{Why individual chief factors can miss the spectrum}\label{sec:gap}

For each chief factor \(A/D\) of \(Q\), form the set of supplements
\(N\in\M\) acting nontrivially on \(A/D\). Let
\(\rho_{\rm ch}(Q,L)\) be the least number of these sets covering
\(\M\), with value infinity if no cover exists. By the recurrence
criterion each such set is persistent, so \(\rho\le\rho_{\rm ch}\).

\begin{theorem}\label{thm:chief-gap}
For any integers \(1\le a\le r\) there are faithful transitive actions
\((Q,L)\) and \((Q',L')\) of supersolvable groups of equal order and
equal permutation degree such that
\[
 \rho(Q,L)=a,\qquad
 \rho_{\rm ch}(Q,L)=\rho(Q',L')=\rho_{\rm ch}(Q',L')=r.
\]
Both groups map onto the same group \(T\). They admit chief series
in which conjugation factors through \(T\) and corresponding factors
are isomorphic as \(T\)-groups. Their minimal normal supplements
correspond bijectively with matching images in \(T\).
\end{theorem}

\begin{proof}
Write \(r=r_1+\cdots+r_a\) with \(r_j\ge1\), and put \(n_j=2r_j-1\).
Take
\[
 T=\bigoplus_{j=1}^a\F_2^{n_j},\qquad
 \lambda(t)=\sum_j\sum_{h\ {\rm odd}} t_{jh},\qquad B=\ker\lambda .
\]
Let \(P=\prod_j P_j\) with \(P_j=\UT_{n_j+1}(\F_3)\).
Here \(\UT_b(R)\) is the group of upper unitriangular matrices
of size \(b\) over \(R\). In block \(j\) let \(t\) act on the root subgroup
\(X_{uv}=\{1+xE_{uv}\mid x\in\F_3\}\), \(u<v\), by the sign
\[
 (-1)^{\eta_{juv}(t)},\qquad
 \eta_{juv}(t)=\sum_{h=u}^{v-1}t_{jh}.
\]
This is diagonal conjugation with consecutive diagonal ratios
\((-1)^{t_{jh}}\). Let \(V\) be the direct sum of one copy of
\((\F_3,+)\) per root, with the same signs. Set
\(Q=P\rtimes T\), \(Q'=V\rtimes T\) and \(L=L'=B\).
There is one free matrix entry per root, so the orders and degrees agree.

Write \(K=P\) or \(V\). The simple roots detect every coordinate of
\(T\), so its action on \(K\) is faithful. A normal subgroup contained
in \(B\) centralizes \(K\), hence is trivial. For any normal supplement
of \(B\) the quotient is an image of \(B\), so the supplement contains
the entire \(3\)-group \(K\). In \(T\) a subspace supplements \(B\)
exactly when it contains some \(t\) with \(\lambda(t)=1\).
Thus the minimal normal supplements are precisely
\(N_t=K\rtimes\langle t\rangle\), one for each such \(t\).

In \(P\) insert root groups in decreasing order of \(v-u\), breaking
ties arbitrarily. Commuting a root with any elementary transvection
produces only roots of greater height, so every partial product is
normal and \(P\) centralizes each successive factor. In \(V\) insert
the lines in the same order. Both series have factors of order three
with the indicated signs. Lifting the same full flag in \(T\) completes
them by central factors of order two, proving supersolvability.
By the equivariant Jordan--H\"older theorem these series account for
all chief-factor actions.

A selection of root characters covers all labels exactly when it spans
\(\lambda\) over \(\F_2\), since otherwise their common kernel contains
a vector outside \(B\). In block \(j\) each character is an interval
indicator. Extend binary coefficient vectors by zeros at both ends
and take consecutive differences. An interval has two nonzero
differences, whereas the alternating vector \((1,0,1,\ldots,1)\)
has \(2r_j\). Thus at least \(r_j\) intervals are needed, and the odd
singletons suffice. Summing gives \(\rho_{\rm ch}=r\) for both groups.

For \(Q'\), take a nonempty family of labels. Suppose that for
each root some label in this family acts trivially on it. Project onto that root line extended by \(T\).
The corresponding supplement projects to an abelian normal subgroup.
Two occurrences of that label kill every left-normed term in this
projection. Indeed the first puts the value in the subgroup and
intervening commutators preserve it. Taking every label twice kills
all projections. Their kernels intersect trivially, so the family
fails persistence. Thus each persistent family lies in one root's
activity set. The opposite implication follows from
Proposition~\ref{prop:recur}, giving \(\rho(Q',L')=r\).

For \(Q\), let \(F_j\) consist of labels with nonzero \(j\)th block.
If a nonempty family lies in no \(F_j\), then in each projection onto
\(P_j\rtimes T\) some label projects to \(P_j\times\langle t\rangle\),
nilpotent of class at most \(n_j\). After the first occurrence each
further occurrence advances the lower central series, whose terms
are characteristic in that normal subgroup. Repeating every label
\(1+\max_j n_j\) times therefore kills all projections. The projections
together distinguish all elements of \(Q\).

Conversely, take any nonempty list from \(F_j\).
Along \(X_{1v}\) for \(2\le v\le n_j+1\) the characters are the
successive prefix sums. Each label acts by inversion somewhere along
this sequence. Assign each occurrence to such a root. Start with
\(1+E_{12}\) and at each root commute with the assigned elements
\(t\), retaining a nonzero parameter since inversion gives an
invertible commutator map on \(\F_3\). To pass to the next root use
\[
 [1+xE_{1v},1+E_{v,v+1}]=1+xE_{1,v+1}.
\]
The initial and transition elements belong to every supplement.
Giving these extra entries any label from the list yields a nonzero
term. Deleting the extra entries at the subgroup level shows that
the original list has nontrivial symmetric commutator.

Thus the \(F_j\) cover all labels by persistent sets. The unit vectors
at the first position of each block require \(a\) different sets,
giving \(\rho(Q,L)=a\).
\end{proof}

For \(a=1\) and \(r=2\) both spectra are empty despite the different
parameters. For \(a=2\) and \(r=3\), Theorem~A gives the empty
spectrum and \(\{2\}\). Taking \(a=3\) and increasing \(r\) gives
arbitrarily large gaps with both spectra nonempty.

\begin{example}[Why the order in \eqref{eq:stable} matters]
Put \(P=\UT_3(\F_4)\) and \(T=\F_3^2\). A vector \((a,b)\) acts
on \(X_{12},X_{23},X_{13}\) by the respective scalars
\(\omega^a,\omega^b,\omega^{a+b}\), where \(\omega\) has order three.
In \(Q=P\rtimes T\) take \(L=\{(a,a):a\in\F_3\}\le T\). The action on \(Q/L\)
is faithful since \(T\) acts faithfully on \(P\). As in the proof
above the minimal supplements contain \(P\), and their images are
the three lines other than \(L\). Name the supplements \(A,B,C\) in the order
of the spanning vectors \((1,0),(0,1),(1,-1)\).

Commutation with a scalar different from one gives a surjection
on its root group, and \([X_{12},X_{23}]=X_{13}\). Hence
\[
\begin{array}{rcccccc}
 Q&\xrightarrow{R_A}&X_{12}X_{13}&\xrightarrow{R_B}& X_{13}
      &\xrightarrow{R_C}&1\\
 Q&\xrightarrow{R_C}&P&\xrightarrow{R_A}& X_{12}X_{13}
      &\xrightarrow{R_B}&X_{13}.
\end{array}
\]
For \(N=A,B,C\), the first bracket \([Q,N]\) is \(P\), since
\(N\) contains \(P\) and \([P,T]=P\). Then \([P,A]=X_{12}X_{13}\),
which is fixed by commutation with \(A\). Commuting this subgroup
with \(B\) leaves \(X_{13}\), fixed by commutation with \(B\).
The subgroup \(C\) centralizes \(X_{13}\) but acts nontrivially on
both simple roots, so \([P,C]=P\). Thus the
product over orders is nontrivial. The three root factors have
kernels on \(T\) given by \(a=0\), \(b=0\), and \(a+b=0\), respectively.
Each kernel contains one label image. These root factors, with the
center first, and the trivial-action factors of \(T\) give a chief
series. Hence the recurrent value in Proposition~\ref{prop:recur}
is \(1\).
\end{example}

\section{What a fixed family forces}\label{sec:graph}

Join distinct tests \(E,E'\) by an edge when \(E\cup E'=I\).
We call this the cover graph of the tests. A permutation group is regular if it
acts transitively with trivial point stabilizers. We work with faithful
images throughout. We now keep the tests fixed and ask
which properties hold for every action they admit.

\begin{lemma}\label{lem:regular}
Two elementwise commuting transitive permutation groups on a finite set are
regular and are full centralizers of each other in the symmetric group.
In the diagram \eqref{eq:diagram}, adjacent tests give such groups.
\end{lemma}
\begin{proof}
This is the transitive case of the standard centralizer argument
\cite[Theorem~4.2A]{DM}. An element centralizing a transitive group is determined by its value
at one point. A transitive subgroup of that centralizer therefore
has size exactly the degree and exhausts the centralizer. Apply this
in both directions. For an edge, \([D_E,D_{E'}]\le D_I=1\).
\end{proof}

Identifying the points with one regular group \(A=D_E\) by evaluation
at \(L\) identifies \(D_{E'}\) with right translations. Since \(A\)
is normal, \(Q=A\rtimes L\), with \(L\) acting faithfully by
automorphisms. Composing left and right translations at inverse
elements gives \(\Inn(A)\le L\). Every intermediate subgroup between
\(L\) and \(Q\) is \(UL\) for an \(L\)-invariant subgroup \(U\le A\).
Since \(\Inn(A)\le L\), each \(U\) is normal in \(A\) and hence
in \(Q\). Thus \((UL)(VL)=UVL=VUL=(VL)(UL)\) for any two such
subgroups. Equivalently, each intermediate subgroup is generated
by \(L\) and its own core, as in \cite[Proposition~2.6(a)]{MP}.
The lattice is modular by the subgroup modular law with these
products as joins. The correspondence through the core transfers
both conclusions to \([H,P]\).

\begin{theorem}[Cover graph criterion]\label{thm:graph}
Fix a test family. In (i) one may use either relative or absolute
realizations. In (ii) use relative realizations, or absolute ones
under pair coverage.
\begin{enumerate}
\item Every action has an abelian regular normal subgroup exactly when
the cover graph is nonbipartite. The criterion is unchanged if normality
is dropped.
\item Every action has a regular normal subgroup exactly when the
graph has an edge. Again the criterion is unchanged if normality is
dropped. An edge is also necessary and sufficient for universal
modularity of \([H,P]\), or for universal pairwise permutability there.
\end{enumerate}
\end{theorem}

\begin{proof}
Along a walk of positive length the tested groups alternate between a regular group and
its centralizer by Lemma~\ref{lem:regular}. An odd cycle identifies
the two, so the group is abelian. An edge gives the other positive
assertions as above.

\emph{Bipartite graphs.}
Let \(A\ne1\) be any finite group of class at most two and
\(\Inn(A)\le L\le\Aut(A)\). In \(Q=A\rtimes L\) acting on \(A\),
the left and right regular copies \(A_+,A_-\) lie in \(Q\) and are
normal. Indeed the right copy is the centralizer of the left copy,
and the inner automorphisms put it inside \(Q\). Label a bipartite
graph by these groups according to a two-colouring. A cover of size
two receives commuting labels. A cover of size at least three has
trivial commutator because \(A_+A_-\) has class at most two. Thus
Theorem~\ref{thm:test} gives a relative realization, absolute under
pair coverage.

We need one such action with no abelian regular subgroup at all.
Take \(V=\F_2^3\), \(W=\bigwedge^2 V\), and define \(A\) on \(V\oplus W\)
by
\[
 (v,z)(w,t)=\Big(v+w,z+t+\sum_{i<j}v_iw_j e_i\wedge e_j\Big).
\]
Bilinearity gives associativity, with identity zero and inverses
obtained by solving the second coordinate. The commutator is
\(v\wedge w\) in \(W\). Thus \(Z(A)=[A,A]=W\).
With \(L=\Inn(A)\), the action is
\[
       Q=(A\times A)/\Delta W,\qquad x\longmapsto axb^{-1}.
\]
Indeed the kernel consists precisely of diagonal central elements.
Here \(|A|=64\), \(|Q|=512\) and \(Z(Q)=(W\times W)/\Delta W\),
by commuting with each factor separately.

An abelian regular subgroup \(D\) would contain \(Z(Q)\) since
it is its own permutation centralizer. Its image in
\(Q/Z(Q)=V\oplus V\) has dimension three and misses the diagonal
except at zero, since \(D\cap L=1\) and \(Z(Q)\le D\).
Indeed, a lift in \(D\) of a diagonal vector belongs to \(LZ(Q)\),
so it belongs to \(Z(Q)\). The sum of the components is an
isomorphism on the image of \(D\).
Thus its elements are \((Mv,(M+1)v)\) for a linear map \(M\).
In the quotient by \(\Delta W\) the commutator pairing of
\((u,v)\) and \((u',v')\) is \(u\wedge u'+v\wedge v'\). Its vanishing
on this graph forces
\[
                Mv\wedge w+v\wedge Mw=v\wedge w .
\]
Putting \(v=e_i,w=e_j\) gives \(M_{ii}+M_{jj}=1\) for all three
pairs \(i<j\). Summation gives \(0=1\) in \(\F_2\).

\emph{Absolute realizations with a missing pair.}
If no test contains a particular pair, use \(A\) from the preceding
example on those two coordinates, trivial groups elsewhere, and
\(H=\Delta A\). Every tested projection is full, so
\(H^{[\E]}=A\times A\). Its action on cosets of the diagonal, after
factoring out \(\Delta W\), is exactly the preceding \(64\)-point
action. This proves the negative direction of (i) for the remaining
absolute models. The positive direction always follows from the
relative statement.

\emph{Edgeless graphs.}
Every cover has at least three members. A group of class two may
therefore label all tests by itself. Take \(Q=\UT_3(\mathbb Z/4)\),
written as triples with multiplication
\[
      (a,b,c)(a',b',c')=(a+a',b+b',c+c'+ab').
\]
Use \(L=\{(2i,2j,0):i,j\in\{0,1\}\}\).
It meets the center trivially, so it contains no nontrivial normal
subgroup of this \(2\)-group. Its generators are squares, hence
belong to every maximal subgroup. No proper subgroup can supplement
\(L\). This is the Frattini criterion for minimal transitivity
\cite[Theorem~3.1(ii)]{DS}. The degree is \(16\), and \(Q\) itself
has a nontrivial stabilizer, ruling out any regular subgroup.

Finally use the dihedral group of order eight with \(L=1\), a rotation
\(x\) of order four and a reflection \(y\). Put \(U=\langle y\rangle\),
\(W_0=\langle xy\rangle\), \(Z=\langle y,x^2\rangle\).
Then \(U\le Z\), \(W_0\cap Z=1\) and \(U\vee W_0=Q\), violating
modularity since \(U<Z\). The two order-two groups generate \(Q\)
but their product has size four, so they do not permute.
\end{proof}

\subsection{The shortest certificate}

\begin{corollary}\label{cor:cert}
For \(2\le k<m\), the fewest tests of size at most \(k\) forcing an
abelian regular normal subgroup in every relative realization is
\[
 \begin{cases}
  2\ceil{(m-k)/(2k-m)}+1,& 2k>m,\\
  \infty,&2k\le m.
 \end{cases}
\]
The same optimum holds for absolute realizations. Whenever finite,
it is attained by a pair-covering family of \(k\)-sets.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:graph}(i), we need exactly an odd cycle.
For uniform tests complementation gives the Kneser graph on
\(b=m-k\) element sets. Its odd girth is classical
\cite{PT,Den}. We include the count to handle smaller tests and
verify pair coverage. On a cycle of length \(2s+1\) the consecutive
test complements are disjoint. Each coordinate occurs in at most
\(s\) complements and each complement has size at least \(b\).
Thus \((2s+1)b\le sm\). This rules out odd cycles for \(m\le2b\).

For \(e=m-2b>0\) set \(t=\ceil{b/e}\). In \(\mathbb Z/m\mathbb Z\)
take intervals of length \(b\) starting at \(ib\), \(0\le i\le 2t\).
Successive intervals are disjoint including the last and first, since
\(2tb+te=tm\) and \(b\le te<b+e=m-b\). Their complements form an
odd closed walk of minimum possible length by the count, hence a
cycle. If a coordinate pair lay in no test, one of its two points
would occur in each interval, exceeding the combined limit of \(2t\)
occurrences. This proves attainment.
\end{proof}

For example, five tests of size six suffice on ten coordinates.
The omitted cyclic intervals start at \(0,4,8,2,6\) and have length
four. They force the structural conclusion even though the actual
closure of a particular subgroup can depend on additional tests.

\subsection{The boundary at half coverage}

\begin{proof}[Proof of Theorem~C]
For \(m<2k\), the family of all \(k\)-sets contains the attaining
family in Corollary~\ref{cor:cert}. Its odd cycle therefore gives
an abelian regular normal subgroup. Its normalizer acts by affine maps, as is seen
by identifying the points with the subgroup. Conversely, any such
action is realized by using the abelian translation group for every
test. When \(m>2k\) the graph is edgeless, so the degree-\(16\)
example applies. At equality the graph consists of complementary
pairs. The edge argument and the bipartite construction show that
only the class bound on the regular group needs proof.

Fix a coordinate \(i\), put \(R_i=D_{I\setminus\{i\}}\), and write
\(\psi_i\) for the permutation action of \(Q\) on the \(R_i\)-orbits.
We take the image in this action, since its kernel can be larger than
\(R_i\). Join two different tests when their union contains
\(I\setminus\{i\}\). The images of adjacent groups commute by
\eqref{eq:diagram} and remain transitive.

Every pair of tests can be connected by an even walk in this enlarged
graph. Indeed the transpositions interchanging \(i\) with another
coordinate generate the symmetric group. When such a step changes a
test, orient it from \(S\) containing \(i\) to \(T\) omitting \(i\).
Then \(S,S^c,T\) is a walk of length two, since \(S^c\cup T\)
omits only \(i\). The three vertices are distinct for \(k\ge2\).
A complementary pair is also adjacent. Thus the graph is connected
and has an odd closed walk. All tested images are consequently equal
and abelian.

To lift this conclusion put
\[
   T=\langle D_E:E\in\tbinom Ik\rangle,\qquad B=\bigcap_{i\in I}R_i.
\]
We claim that \([T,T]\le B\le Z(T)\).
For any two tests \(E,F\), if \(a\in[D_E,D_F]\), then \(a\in D_E\)
by normality and \(\psi_i(a)=1\) for every \(i\). Write \(o=L\).
For \(i\notin E\) we have \(R_i\le D_E\) and \(a(o)\in R_i(o)\).
Regularity of \(D_E\) forces \(a\in R_i\).

Now fix such an \(i\) and take any \(j\in E\). Since \(\psi_j(a)=1\),
choose \(b\in R_j\) with \(b(o)=a(o)\). A \(k\)-set omitting both
\(i,j\) exists as \(2k-2\ge k\). Its regular group contains both
\(R_i\) and \(R_j\), forcing \(a=b\). This gives \(a\in B\).
Since \(B\) is normal, \(T/B\) is abelian. Also \(B\le D_E\) for
every \(E\) by choosing \(i\notin E\). In particular \(B\le D_{E^c}\)
centralizes \(D_E\), proving the claim. Each edge group \(D_E\)
therefore has class at most two, as required.
\end{proof}

\begin{remark}[Which regular subgroup?]
The bound at half coverage applies to the regular groups supplied
by the tests. Other regular subgroups of the same action can have
larger class. For instance the full affine group on \(\F_2^6\) is
realizable using its translation subgroup. Identify the vector space
with the strictly upper triangular \(4\times4\) matrices \(J\) over
\(\F_2\). The maps \(x\mapsto a+x+ax\), \(a\in J\), are affine
and identify with left multiplication by \(1+a\) on \(1+J\).
They give a regular copy of \(\UT_4(\F_2)\), of class three. Indeed
successive commutators of \(1+E_{12},1+E_{23},1+E_{34}\) give
\(1+E_{14}\), and \(J^4=0\).
\end{remark}

\section{Restriction to the point stabilizer}\label{sec:joint}

To bound the permutation degree, one must know which parts of a
chief series contribute to the index. A chief factor \(A/B\) is
\emph{covered} by \(L\) if \(A\le LB\). A permutation subgroup is
\emph{semiregular} if its point stabilizers are trivial.

\begin{lemma}\label{lem:joint}
Suppose \(\rho(Q,L)>2\), allowing infinity.
\begin{enumerate}
\item On any list of fewer than \(\rho(Q,L)\) chief factors, the
simultaneous conjugation images of \(L\) and \(Q\) agree.
\item Every semisimple abelian normal subgroup of \(Q\), meaning a
direct product of abelian minimal normal subgroups, is semiregular.
\item Every nonabelian chief factor is covered by \(L\).
\item On any nontrivial system of blocks the faithful induced action
has parameter at least \(\rho(Q,L)\).
\end{enumerate}
\end{lemma}

\begin{proof}
Each chief factor has the conjugation kernel of some \(J/J^-\) by
the proof of Proposition~\ref{prop:recur}. Choose a maximal chain
through each such \(J\). By \eqref{eq:rho} the intersection of the
chain centralizers supplements \(L\), hence so does the kernel of the
simultaneous action. This proves (i).

For (ii) work on each primary part \(V=\bigoplus_i V_i\) of the
given subgroup, with the \(V_i\) simple \(Q\)-modules. They remain
simple for \(L\) by (i). Every \(L\)-map \(V_i\to V_j\) is a
\(Q\)-map because the actions on the pair have the same image.
Now \(V\cap L\) is an \(L\)-submodule of the semisimple \(L\)-module
\(V\). Each simple summand of this submodule projects isomorphically
onto some \(V_i\), and is the graph of maps from \(V_i\) to the other
summands. All these maps are \(Q\)-equivariant. Thus \(V\cap L\) is
\(Q\)-normal and trivial by core-freeness. Normality of \(V\) gives
the assertion at every point.

For (iii) take a realization at arity two by Theorem~A, with diagram
\(D_S\) as in \eqref{eq:diagram}. Work modulo the lower member of a
nonabelian chief factor, using the same symbols for images, and denote
the resulting nonabelian minimal normal subgroup by \(A\).
Set \(D_i=D_{\{i\}}\). Since \([D_1,\ldots,D_m]=1\) (number the
coordinates from \(1\) to \(m\)), some \(D_i\) fails to contain \(A\).
Indeed \(A\) is perfect by minimal normality. Hence \(D_i\cap A=1\)
and \(D_i\) centralizes \(A\). For \(j\ne i\) write arbitrary
\(a_j\in A\) as \(h_j e_j\) with \(h_j\in L\) and
\(e_j\in D_{\{i,j\}}\). All the \(e_j\) commute with all of \(A\).
List the \(m-1\) remaining indices as \(j_1,\ldots,j_{m-1}\).
The commuting subgroups \(A,D_i\) allow us to split the bracket
\[
 [h_{j_1},\ldots,h_{j_{m-1}}]
 =[a_{j_1},\ldots,a_{j_{m-1}}]\,
   [e_{j_1}^{-1},\ldots,e_{j_{m-1}}^{-1}].
\]
The last bracket belongs to \(D_I=1\) by \eqref{eq:diagram},
since the pairs \(\{i,j\}\) cover \(I\). Thus \(\gamma_{m-1}(A)\le L\),
which gives \(A\le L\) in this quotient.

For (iv) the block stabilizer \(L'\) containing \(L\) gives the pair
\(Q/K,L'/K\) with \(K=\core_Q(L')\). At any arity realized by
\(Q/L\), the images of the test labels supplement \(L'/K\) and still
satisfy \eqref{eq:cover}. Shrink the images to minimal normal
supplements if needed. Theorem~\ref{thm:test} transfers the
realization. Since \(\rho(Q,L)>2\), Theorem~A recovers the claimed
inequality from inclusion of the spectra.
\end{proof}

\section{The sharp permutation degree}\label{sec:degree}

Let \(Q\ne1\) act faithfully on \(Q/L\), with \(2<\rho(Q,L)\le\infty\).
Fix a chief series \(1=Q_0<\cdots<Q_s=Q\). Write \(V_i=Q_i/Q_{i-1}\),
\(C_i=C_Q(V_i)\) and \(F=F(Q)\). Say that \(L\) \emph{covers}
\(V_i\) if \(Q_i\le LQ_{i-1}\) and \emph{avoids} it if
\(L\cap Q_i\le Q_{i-1}\). By Lemma~\ref{lem:joint} every nonabelian
factor is covered. On an abelian factor the image of \(L\cap Q_i\)
is \(L\)-invariant, hence \(Q\)-invariant by the same lemma.
Thus \(L\) has the cover-avoidance property for every chief factor,
so it is a CAP-subgroup in the terminology of \cite{GS}.
Petrillo \cite{Pet} shows that subdirect subgroups of a direct
product of two finite groups have this property in the product.
Here the ambient group for the property is the faithful image \(Q\),
and we will also need the conjugation kernels of the avoided factors.

If \(\mathcal A\) indexes the avoided factors, the image of \(L\cap Q_i\)
in \(V_i\) is trivial for \(i\in\mathcal A\) and all of \(V_i\)
otherwise. Dividing the order product for \(Q\) by the analogous
product along \(L\cap Q_i\) gives
\begin{equation}\label{eq:degree-product}
 [Q:L]=\prod_{i\in\mathcal A}|V_i|.
\end{equation}

We record how these data behave on passing to a quotient by a normal
subgroup \(K\). The natural \(Q\)-equivariant surjection
\begin{equation}\label{eq:chief-image}
 Q_i/Q_{i-1}\longrightarrow Q_iK/Q_{i-1}K
\end{equation}
has \(Q\)-invariant kernel, so it is an isomorphism whenever its
target is nontrivial. After deleting repetitions the images form a
chief series of \(Q/K\). For each surviving factor, \(K\) acts
trivially on the target and therefore on the source. Thus \(K\le C_i\)
and the centralizer in the quotient is \(C_i/K\). Coverage passes to the
image under \(L\mapsto LK/K\), so any avoided image factor comes
from an avoided factor.

\begin{theorem}[Detection on avoided chief factors]\label{thm:avoided}
If \(\rho(Q,L)>2\), then for every choice of chief series,
\[
 F=\bigcap_{i\in\mathcal A} C_i .
\]
\end{theorem}
\begin{proof}
By \eqref{eq:fit} and the representation of each chief factor as
\(J/J^-\) in Proposition~\ref{prop:recur}, the Fitting subgroup
centralizes every chief factor. This gives one inclusion.

Conversely let \(D\trianglelefteq Q\) centralize every avoided factor.
We prove that \(D\) is nilpotent by induction on the degree, the
faithful action of degree one being trivial. Put \(A=Q_1\). Core-freeness
rules out coverage of \(A\), so \(A\) is elementary abelian of order
a power of \(p\) and \(D\) centralizes \(A\). Replacing \(D\) by \(DA\)
we may assume \(A\le D\), since \(A\le F\).

Set \(K=\core_Q(AL)\). The faithful action on the \(A\)-orbits has
group \(Q/K\), stabilizer \(LK/K\) and degree \([Q:L]/|A|\).
If nontrivial, it still has \(\rho>2\) by Lemma~\ref{lem:joint}.
As \(A\le K\le AL\), we have \(LK=AL\). By \eqref{eq:chief-image},
\(DK/K\) centralizes every avoided factor in the image series. Induction gives
nilpotence of \(D/E\), where \(E=D\cap K\).

On each \(A\)-orbit the group \(A\) acts regularly. Elements of \(E\)
centralize \(A\) and preserve each orbit, so act there as translations.
Thus \(E\) embeds in a product of copies of \(A\) and is elementary
abelian. The product of the minimal \(Q\)-normal subgroups in \(E\)
is the sum of the simple \(Q\)-submodules of \(E\), hence is
semisimple and semiregular by Lemma~\ref{lem:joint}. It contains \(A\)
and has the same orbits, so has order \(|A|\) and equals \(A\).

Let \(M/E\) be the characteristic Hall \(p'\)-subgroup of the
nilpotent group \(D/E\), the product of its Sylow subgroups for
primes other than \(p\).
Averaging its action on \(E\) gives a \(Q\)-invariant decomposition
\[
 E=C_E(M)\oplus [E,M].
\]
Indeed \(E\) is elementary abelian and the action factors through
\(M/E\). The mean of these linear operators commutes with \(Q\)
because \(M\trianglelefteq Q\). Its image is \(C_E(M)\), and its
kernel is the span of the differences \(v^m-v\), since each vector
differs from its mean by a sum of such differences with coefficients
in \(\F_p\). A nonzero second summand would contain a minimal
\(Q\)-normal subgroup in \(E\). It would have to lie in \(A\le C_E(M)\),
contradicting the direct sum. Hence \(M\le C_D(E)\) and the quotient
\(D/C_D(E)\) is a \(p\)-group. The semidirect product
\(E\rtimes(D/C_D(E))\) is itself a finite \(p\)-group, so sufficiently
many successive commutations of \(E\) with \(D\) give \(1\).
As \(D/E\) is nilpotent, the lower central series of \(D\) eventually
lies in \(E\) and then terminates.
\end{proof}

\begin{proposition}\label{prop:degree-budget}
Suppose \(3\le r=\rho(Q,L)<\infty\). There are at least \(r\) noncentral
avoided factors and at least \(r+1\) avoided factors in total. In
particular \([Q:L]\ge 2\cdot 3^r\).
\end{proposition}
\begin{proof}
By Theorem~A, \(FL\ne Q\). Theorem~\ref{thm:avoided} and
Lemma~\ref{lem:joint} now require at least \(r\) noncentral avoided
factors, since the intersection of fewer than \(r\) chief-factor
centralizers supplements \(L\).

Suppose there are just \(r\) avoided factors, and reindex them from
\(1\) to \(r\). Put \(D_i=\bigcap_{j\ne i}C_j\). Each \(D_i\)
supplements \(L\), and \([D_i,D_j]\le D_i\cap D_j=F\) for \(i\ne j\).
On the set of \(F\)-orbits the images of the \(D_i\) are therefore
pairwise commuting transitive groups. By Lemma~\ref{lem:regular} the
first two are regular and mutual centralizers. A third lies in both
and is transitive, so all three coincide. Thus every image equals the
same abelian regular normal subgroup of \(Q/K\), for \(K=\core_Q(FL)\).

The action on the \(F\)-orbits has degree greater than one and still
has parameter greater than two by Lemma~\ref{lem:joint}(iv).
Equation~\eqref{eq:degree-product} applied to this action gives an
avoided factor of its image chief series. It comes from some avoided
\(V_j\) of \(Q\). The image of \(D_j\) lies in \(F(Q/K)\), hence
centralizes that factor. By \eqref{eq:chief-image} its centralizer is
\(C_j/K\). Thus \(D_j\le C_j\), whence \(D_j\le F\), contradicting
\(D_jL=Q\). This proves the counts. A noncentral factor has order
at least three, so \eqref{eq:degree-product} gives the bound.
\end{proof}

\begin{proposition}[Equality]\label{prop:degree-equality}
If \(3\le r=\rho(Q,L)<\infty\) and \([Q:L]=2\cdot3^r\), the action is
permutation-isomorphic to the parity action of Theorem~\ref{thm:parity}.
\end{proposition}
\begin{proof}
We first determine \(Q/F\) and the image of \(L\) there. The
rest of the argument rules out extra elements of \(F\cap L\),
which the index alone would not see.

\emph{The quotient and the stabilizer.}
By Proposition~\ref{prop:degree-budget} and \eqref{eq:degree-product},
every chief series has precisely \(r\) noncentral avoided factors of
order three and one more avoided factor of order two. Reindex the
noncentral ones from \(1\) to \(r\). Each \(Q/C_i\cong C_2\).
By Theorem~\ref{thm:avoided} the conjugation homomorphism
\[
 Q/F\longrightarrow\prod_{i=1}^r Q/C_i\cong \F_2^r
\]
is injective. The image contains each coordinate line, since
\(\bigcap_{j\ne i}C_j\) supplements \(L\) and \(F\) does not.
Thus \(Q/F=\F_2^r\) in these coordinates. Write \(\chi_i\) for
the coordinate forms. The index \([Q:FL]>1\) divides both \(2^r\)
and \(2\cdot3^r\), so is two. No coordinate line lies in \(FL/F\),
again by the supplement property. Therefore \(FL/F\) is the kernel
of \(\lambda=\sum_i\chi_i\).

Put \(U=F\cap L\), so \([F:U]=3^r\). For each prime \(p\ne3\),
the Sylow \(p\)-subgroup \(F_p\) of \(F\) is normal in \(Q\), and
\([F_p:F_p\cap U]=[F_pU:U]\) divides \(3^r\). Thus \(F_p\le L\)
and \(F_p=1\). Now \(F\) is a \(3\)-group. Choose a Sylow \(2\)-subgroup
\(T\) of \(Q\) containing a Sylow \(2\)-subgroup of \(L\). Identifying \(T\) with \(Q/F\)
gives
\[
 Q=F\rtimes T,\qquad L=U\rtimes B,\qquad B=\ker\lambda\le T .
\]

\emph{The possible characters.}
On every chief factor inside \(F\), conjugation factors through \(T\).
Commuting involutions over \(\F_3\) are simultaneously diagonalizable,
so the factor has order three and action \(t\mapsto(-1)^{\chi(t)}\)
for some \(\chi\in T^*\). If \(\chi=\sum_{i\in J}\chi_i\) with
\(|J|\ge2\), intersect its centralizer with all \(C_i\) for \(i\notin J\).
The intersection maps into \(B\) and cannot supplement \(L\). This
uses only \(1+r-|J|<r\) chief factors, contradicting
Lemma~\ref{lem:joint}. Thus only \(0,\chi_1,\ldots,\chi_r\) occur.

In any chief series through \(F\), all factors above \(F\) are central.
The \(r\) noncentral avoided factors therefore lie below \(F\), and
there are no other avoided factors below \(F\) since \([F:U]=3^r\).
Their characters include every \(\chi_i\) by Theorem~\ref{thm:avoided},
so each occurs exactly once among the avoided factors.

\emph{Fixed points.}
If a \(2\)-group \(H\) acts on a group \(P\) of odd order and
\(N\trianglelefteq P\) is \(H\)-invariant, every \(H\)-fixed coset
in \(P/N\) has an \(H\)-fixed representative. Indeed, its odd size
forces a singleton orbit. Hence
\[
 |C_P(H)|=|C_N(H)|\,|C_{P/N}(H)|.
\]
Each \(\chi_i\) is nonzero on \(B\), so \(B\) and \(T\) have the
same fixed points on each chief factor below \(F\). Multiplication
along the series gives \(C_F(B)=C_F(T)\). Intersect the same series
with \(U\). The nontrivial factors of the intersection series are
\(B\)-isomorphic to the covered factors below \(F\). The omitted
factors have no nonidentity \(B\)-fixed points. Thus
\(|C_U(B)|=|C_F(B)|\), giving \(F_0=C_F(T)\le U\).

\emph{Generators and their commutators.}
Let \(t_1,\ldots,t_r\) be the basis of \(T\) dual to the \(\chi_i\), and put
\[
 T_i=\ker\chi_i,\qquad
 X_i=\{x\in C_F(T_i):x^{t_i}=x^{-1}\},\qquad P_i=\langle X_i\rangle .
\]
Let \(\Phi(F)\) denote the intersection of the maximal subgroups of \(F\).
The Frattini quotient \(F/\Phi(F)\) is elementary abelian since maximal
subgroups have index three. Its simultaneous eigenspaces for \(T\)
can have only the characters just listed, by refining through
\(\Phi(F)\) to a chief series. The fixed subspace lifts to \(F_0\) by the coset
argument. A vector \(v\) of character \(\chi_i\) lifts to some
\(f\in C_F(T_i)\). Then \(f^{-1}f^{t_i}\in X_i\) maps to
\(-2v=v\). These subspaces exhaust the Frattini quotient, so
\[
 F=\langle F_0,P_1,\ldots,P_r\rangle .
\]

Take \(x\in X_i\), \(y\in X_j\) with \(i\ne j\). If \([x,y]\ne1\),
choose \(s\) with \([x,y]\in\gamma_s(F)\setminus\gamma_{s+1}(F)\).
Modulo \(\gamma_{s+1}(F)\) the commutator is central in \(F\).
Thus its image is inverted by \(t_i\) and \(t_j\) and fixed by the
other basis elements. The cyclic subgroup it generates has a unique
subgroup of order three. This subgroup is \(Q\)-invariant, since
\(F\) centralizes the section and each generator of \(T\) acts on
the cyclic subgroup by a sign. Its inverse image in \(\gamma_s(F)\),
modulo \(\gamma_{s+1}(F)\), is therefore a chief factor with the
excluded character \(\chi_i+\chi_j\).
Hence the \(P_i\) commute pairwise. Both \(F_0\) and \(T\) normalize
each \(X_i\), so every \(P_i\) is normal in \(Q\). Each is nontrivial,
since otherwise \(t_i\) would fix every generator of \(F\) despite
the occurrence of \(\chi_i\).

\emph{The orders of the \(P_i\).}
Take a chief series through \(P_i\) and \(F\). Since \(T_i\)
centralizes \(P_i\), only \(0\) and \(\chi_i\) occur below \(P_i\).
At most one such factor is avoided, so \([P_i:P_i\cap L]\le3\).
Nontriviality, normality and core-freeness force equality. All
\(P_i\)-orbits have length three. On each orbit the image of this
\(3\)-group is cyclic of order three. Faithfulness therefore embeds
\(P_i\) in a product of copies of \(C_3\).

Now \(P_i\) is abelian and \(T\) acts on all of it by the signs
prescribed on \(X_i\). Thus \(U\cap P_i\) is invariant under \(T\),
under \(F_0\le U\), and under all \(P_j\). It is normal in \(Q\)
and lies in \(L\), so is trivial. Hence \(|P_i|=3\).
The \(3\)-group \(F_0\) normalizes and hence centralizes every \(P_i\) since
\(|\Aut(C_3)|=2\). It is therefore normal in \(Q\) and lies in \(L\),
giving \(F_0=1\). The \(r\) commuting groups \(P_i\) now give
\(|F|\le3^r=[F:U]\). Consequently \(U=1\) and \(F\) is their
direct product. The independent signs of \(T\) give \(Q\cong S_3^r\)
with \(L=B\), as required.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~B]
Propositions~\ref{prop:degree-budget} and~\ref{prop:degree-equality}
give the bound and the necessity of the equality case.
Theorem~\ref{thm:parity} gives its converse. At fixed arity \(k\ge2\),
Theorem~A requires \(k<\rho(Q,L)<\infty\) when \(F\) is intransitive.
Thus the least degree is \(2\cdot3^{k+1}\), attained only by the
parity action with \(r=k+1\). Its minimum coordinate count is
\((k+1)^2\) by Theorem~\ref{thm:parity}.
\end{proof}

\begin{remark}[Range of the minimum]
The intransitivity condition in Theorem~B is essential. At any
\(k\ge2\), the even words in \(C_2^{k+1}\) have full \(k\)-coordinate
projections and give the regular action of \(C_2\). Its Fitting
subgroup is transitive. The hypothesis excludes exactly the actions
that can persist through all arities, by Theorem~A.
\end{remark}

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.


\clearpage

\small
\begin{thebibliography}{99}
\setlength{\itemsep}{3pt}
\bibitem{AMseq}
E.~Aichinger and N.~Mudrinski, Finite representation of commutator
sequences, \emph{Internat. J. Algebra Comput.} \textbf{32} (2022),
1513--1543. \doi{10.1142/S0218196722500680}. \arxiv{2203.09411}.

\bibitem{DS}
F.~Dalla Volta and J.~Siemons, On solvable minimally transitive
permutation groups, \emph{Des. Codes Cryptogr.} \textbf{44} (2007),
143--150. \doi{10.1007/s10623-007-9078-1}.

\bibitem{Den}
T.~Denley, The odd girth of the generalised Kneser graph,
\emph{European J. Combin.} \textbf{18} (1997), 607--611.
\doi{10.1006/eujc.1996.0122}.

\bibitem{DM}
J.~D.~Dixon and B.~Mortimer, \emph{Permutation Groups}, Graduate
Texts in Mathematics, vol.~163, Springer, New York, 1996.
\doi{10.1007/978-1-4612-0731-3}.

\bibitem{Gor65}
Yu.~M.~Gorchakov,
\href{https://www.mathnet.ru/eng/sm4360}{On locally normal groups},
\emph{Mat. Sb. (N.S.)} \textbf{67(109)} (1965), no.~2,
244--254 (in Russian).

\bibitem{Gottlob}
G.~Gottlob, On minimal constraint networks, \emph{Artificial Intelligence}
\textbf{191--192} (2012), 42--60. \doi{10.1016/j.artint.2012.07.006}.

\bibitem{GTZ}
B.~Green, T.~Tao and T.~Ziegler,
An inverse theorem for the Gowers \(U^{s+1}[N]\)-norm,
\emph{Ann. of Math.} (2) \textbf{176} (2012), 1231--1372.
\doi{10.4007/annals.2012.176.2.11}. \arxiv{1009.3998}.

\bibitem{GS}
X.~Guo and K.~P.~Shum, Cover-avoidance properties and the structure of
finite groups, \emph{J. Pure Appl. Algebra} \textbf{181} (2003),
297--308. \doi{10.1016/S0022-4049(02)00327-4}.

\bibitem{IKKW}
P.~M.~Idziak, P.~Kawa{\l}ek, J.~Krzaczkowski and A.~Wei{\ss},
Satisfiability problems for finite groups, in \emph{49th International
Colloquium on Automata, Languages, and Programming}, LIPIcs
\textbf{229} (2022), 127:1--127:20. \doi{10.4230/LIPIcs.ICALP.2022.127}.

\bibitem{KMR}
K.~A.~Kearnes, P.~Mayr and N.~Ru\v{s}kuc, Solvable quotients of subdirect
products of perfect groups are nilpotent, \emph{Bull. Lond. Math. Soc.}
\textbf{50} (2018), 1016--1026. \doi{10.1112/blms.12196}.
\arxiv{1804.02999}.

\bibitem{Ku}
B.~Kuckuck, Subdirect products of groups and the
\(n\)-\((n+1)\)-\((n+2)\) conjecture, \emph{Quart. J. Math.}
\textbf{65} (2014), 1293--1318. \doi{10.1093/qmath/hau004}. \arxiv{1107.2590}.

\bibitem{LW}
J.~Y.~Li and J.~Wu, On symmetric commutator subgroups, braids, links
and homotopy groups, \emph{Trans. Amer. Math. Soc.} \textbf{363} (2011),
3829--3852. \doi{10.1090/S0002-9947-2011-05339-0}. \arxiv{1002.0429}.

\bibitem{Mayr}
P.~Mayr, Mal'cev algebras with supernilpotent centralizers,
\emph{Algebra Universalis} \textbf{65} (2011), 193--211.
\doi{10.1007/s00012-011-0124-5}.

\bibitem{MR}
P.~Mayr and N.~Ru\v{s}kuc, Generating subdirect products,
\emph{J. Lond. Math. Soc.} (2) \textbf{100} (2019), 404--424.
\doi{10.1112/jlms.12221}.

\bibitem{Mills}
W.~H.~Mills, Covering designs I: coverings by a small number of subsets,
\emph{Ars Combin.} \textbf{8} (1979), 199--315.

\bibitem{MP}
M.~Muzychuk and F.~Pakovich, Jordan--H\"older theorem for
imprimitivity systems and maximal decompositions of rational
functions, \emph{Proc. Lond. Math. Soc.} (3) \textbf{102} (2011),
1--24. \doi{10.1112/plms/pdq009}. \arxiv{0712.3869}.

\bibitem{Opr}
J.~Opr\v{s}al, A relational description of higher commutators in
Mal'cev varieties, \emph{Algebra Universalis} \textbf{76} (2016),
367--383. \doi{10.1007/s00012-016-0391-2}. \arxiv{1412.5776}.

\bibitem{Pet}
J.~Petrillo, CAP-subgroups in a direct product of finite groups,
\emph{J. Algebra} \textbf{306} (2006), 432--438.
\doi{10.1016/j.jalgebra.2006.09.002}.

\bibitem{PT}
S.~Poljak and Z.~Tuza, Maximum bipartite subgraphs of Kneser graphs,
\emph{Graphs Combin.} \textbf{3} (1987), 191--199.
\doi{10.1007/BF01788540}.

\end{thebibliography}
\end{document}